\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,fancyhdr,enumitem,array}
\usepackage[unicode,colorlinks=true,pdfencoding=auto,bookmarksnumbered=true]{hyperref}
\definecolor{ink}{HTML}{162F42}
\definecolor{green}{HTML}{00625A}
\definecolor{slate}{HTML}{495F70}
\hypersetup{urlcolor=green,linkcolor=green,citecolor=green,
pdftitle={Heights at equal central charge on Calabi--Yau threefolds},
pdfauthor={Christopher D. Long},
pdfsubject={Moore's attractor conjectures. Paper III}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\OO}{\mathcal O}

\newcommand{\tf}{\mathrm{free}}

\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Tr}{Tr}

\setlist{leftmargin=1.7em,topsep=.3em,itemsep=.35em,parsep=0pt}
\newcommand{\hs}{h_{\mathrm{st}}}
\newcommand{\vol}{h_{\mathrm{vol}}}
\newcommand{\idx}{S_{\mathrm{ind}}}
\newcommand{\Dih}{D_4}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Heights at equal central charge\\[2pt]on Calabi--Yau threefolds}
\author{\href{https://orcid.org/0009-0002-7614-381X}{Christopher D. Long}}
\date{\small Paper III\quad$\cdot$\quad 14 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
We study the two successive minima of the squared central charge
on the rank-two attractor lattice of a family of free dihedral
quotients of abelian threefolds. For $M=2^n$ we exhibit two fibers
with the same first minimum $8\sqrt5\,M$ and arithmetic heights
differing by $\log M+O(1)$. The estimate holds uniformly over
all number fields of definition and all forms of both fibers.
We define the height using top forms integral at vertical divisors
and prove agreement with the relative dualizing lattice on every
regular model. In the full family the limiting ratios of height
to the logarithm of the first minimum fill $[1/2,3/2]$. For the
second minimum the ratio tends uniformly to $1/2$. The proof
combines an integral pullback calculation with a uniform bound
on the cost of arithmetic descent. We also characterize the rank-two locus in
the marked dihedral family and give norm-polarized models over
abelian extensions of the full period field. We deduce an incompatibility
between height and entropy laws under this convention and explain
what the protected index on the covering tori can test.
\end{abstract}

\section{The question and the result}
Let $X$ be a smooth projective complex threefold with a nowhere
vanishing holomorphic three-form $\Omega$, unique up to scale. Write
\[
 P_X=H^3(X,\Z)_{\tf}\cap
 (H^{3,0}\oplus H^{0,3}),\qquad
 z_X(c)^2=\frac{|\int_X\Omega\wedge c|^2}
                     {i\int_X\Omega\wedge\overline\Omega}.
\]
Here the free quotient means integral cohomology modulo torsion,
viewed inside complex cohomology. We work
with $P_X$ of rank two and set $q(X)=\min_{0\ne c\in P_X}z_X(c)^2$.
Write $q_2(X)$ for the least bound on squared central charge
admitting two real-linearly independent classes in $P_X$.
This is a cohomological charge convention. It leaves separate the
questions of stability, realization by branes and the choice of a
physical charge lattice. We use natural logarithms.

Moore proposed a connection between height and entropy
\cite[\S13.3]{Moore}. Miller and Moore explicitly allowed a choice of
arithmetic model \cite[\S3]{MM}. This freedom matters even at a
fixed complex point. We address the following difficulty with testing
a height law. A calculation with a particular good model can give an
incorrect answer to an existence question about \emph{some} model.
On the family below we can control the entire choice at once.

Put $u=i\sqrt5$, $K=\Q(u)$, $E_\tau=\C/(\Z+\tau\Z)$ and let
\begin{equation}\label{params}
 a,b\ge1,\qquad (5a,b)=1,\qquad M=ab,\qquad
 A'=E_{au}^{\,2}\times E_{bu/(5a)} .
\end{equation}
The parameters are integers. Write $X_{a,b}$ for the quotient of $A'$
in \eqref{action}. A form over a number field $F\subset\C$ means a
variety $Y/F$ with $Y_\C\simeq X_{a,b}$. We allow the field, the
form and the identification to vary at each term. Such a form is
projective. Over a finite Galois field of identification, tensor
all conjugates of a very ample line bundle. The factors are
permuted by Galois, so this ample bundle descends.

\begin{theorem}\label{main}
The threefolds $X_{a,b}$ belong to one connected family of
Calabi--Yau threefolds with $h^{1,0}=h^{2,0}=0$. For every form $Y/F$,
\begin{align}
 q(X_{a,b})&=8\sqrt5\,M,\qquad q_2(X_{a,b})=10\sqrt5\,Ma^2,\label{q}\\
 \left|\vol(Y/F)-\hs(A')\right|&\le C,\label{uniform}\\
 \vol(Y/F)&=\tfrac12\log M+\log a+
 O\big(\log\log(3M)\big).\label{slope}
\end{align}
Here $C$ is absolute for this family. The last error is $O(1)$
if all prime factors of $M$ belong to a fixed finite set. In particular
$\vol(Y/F)/\log q_2(X_{a,b})\to1/2$ uniformly as $M\to\infty$.
The first minimum is attained by a unique pair of opposite primitive classes.
The height of Definition~\ref{defheight} is always defined here
and agrees with the metrized line of global relative dualizing forms
on any proper flat regular model.
\end{theorem}

For example, take $M=2^n$ and choose the two forms independently.
The estimates in the table hold for \emph{every} such choice.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$(a,b)$ & elliptic conductors & $q$ & $\vol(Y/F)$\\
\midrule
$(1,M)$ & $1,1,M$ & $8\sqrt5\,M$ & $\tfrac12\log M+O(1)$\\
$(M,1)$ & $M,M,M$ & $8\sqrt5\,M$ & $\tfrac32\log M+O(1)$\\
\bottomrule
\end{tabular}
\end{center}
Thus even the shortest charges give incompatible slopes. By
interleaving the two rows we obtain a single sequence on which
$\vol/\log z^2$ has no limit. Both minima are useful here.
Their ratio $q_2/q=5a^2/4$ recovers the conductor parameter $a$
that the first minimum misses. Section~\ref{laws} explains the
consequences for the conjectures and the precise role of entropy.

\paragraph{Relation to prior work.}
Moore already treats inequivalent charges at the same area and
the extreme plane at a fixed fiber \cite[\S\S3,8.1]{Moore}.
His height heuristic \cite[\S7]{Moore0}, \cite[\S13.3]{Moore}
concerns selected sequences and discusses isogeny corrections.
Our torus discriminant $20M^2$ for $M>1$ is outside his
fundamental-discriminant illustration. Miller--Moore highlight both model
choice and a possible conflict between the strong laws for maximal
orders \cite[\S\S3,5]{MM}. Our varying conductors address the
quantifiers of their ordinary limit formulations. The two preceding
papers concern arithmeticity and charge discriminants \cite{I,II}.
The author's earlier notes \cite[\S\S10--16]{Notes} give the
precursor examples, the twist construction, and the fixed-fiber
and conditional arguments.

The dihedral quotient goes back to Oguiso--Sakurai
\cite[Theorem (0.1) and Example (2.18)]{OSak}.
We use Catanese--Demleitner's construction and classification
\cite[Theorem 1.1]{CD}, \cite[Theorem 0.1]{CD2} in the
presentation of Monti \cite{Monti}. Monti also computes the
automorphisms. We give a direct proof in the isogenous CM case
to track fields of definition. We use Nakkajima--Taguchi for the
elliptic conductor correction \cite{NT,Hab}. The new points here
are the integral pullback lattice, the comparison of both minima
with height, and uniformity when the fiber, field and twist all
vary. The protected index and its leading asymptotic on the
torus are inputs from \cite{CGMS,Sen}.
\section{Six cycles on the dihedral quotient}\label{cycles}
Write $E=E_\tau$, $E'=E_{\tau'}$ for the two curves of \eqref{params}.
In complex coordinates $z_j=x_j+\tau_j y_j$, with
$(\tau_1,\tau_2,\tau_3)=(\tau,\tau,\tau')$, set
\begin{equation}\label{action}
 \begin{split}
 r(z)&=(z_2,-z_1,z_3+1/4),\\
 s(z)&=(z_2+(\tau+1)/2,z_1+\tau/2,-z_3),\\
 H&=\langle r,s\rangle,\qquad X=A'/H,\qquad \pi:A'\to X.
 \end{split}
\end{equation}
To compare with \cite[Example (2.18)]{OSak}, take their curves
to be $E',E$ and their torsion points $1/4,\tau/2,(\tau+1)/2$.
In the new coordinates $(z_3,z_2,z_1-1/8)$ their generators
become $r,sr$, respectively. They write $D_8$ for the dihedral
group of order eight.

The translation $w=s^2$ adds $(1/2,1/2,0)$. The action is free of
order $e=16$, with translation subgroup $\langle w\rangle$ and
linear group $\Dih$ of order eight \cite[Definition 3.1 and Lemma 3.2]{Monti}.
In particular the intermediate cover
\[
 A=B_0\times E',\qquad B_0=E^2/\langle(1/2,1/2)\rangle
\]
has degree eight over $X$. Varying $\tau,\tau'$ in the upper half-plane
gives a connected family. The linear action has determinant one and
no invariant vectors or covectors, proving the assertions about forms.
All the curves are CM at the parameters of \eqref{params}. The curves
and the torsion translations are defined over number fields.

Write products of forms for wedges and put
\[
 U=dx_1dx_2,\quad V=dx_1dy_2+dy_1dx_2,\quad W=dy_1dy_2,
 \qquad l=dx_3,\quad t=dy_3 .
\]
\begin{proposition}\label{periods}
In the ordered integral invariant basis $(Ul,Vl,Wl,Ut,Vt,Wt)$,
the image of $\pi^*:H^3(X,\Z)_{\tf}\to H^3(A',\Z)$ is
\[
 8\Z\oplus4\Z\oplus4\Z\oplus4\Z\oplus2\Z\oplus2\Z .
\]
\end{proposition}
\begin{proof}
The square of $r$ forces even degree in the first four real
coordinates, hence degree two. The factor multiplying $l$ or $t$
must be fixed by $r$ and negated by $s$. On the six coordinate
two-forms these equations leave precisely $U,V,W$ over $\Z$.
The alternating cup product in this basis has determinant $4$,
since $U,W$ pair with absolute coefficient one and $V^2$ has
absolute coefficient two. Transfer identifies the rational invariant
space with $H^3(X,\Q)$. For the real Betti number compare
\cite[\S3, case 207.1]{DHS}.

Each row of the following table gives an affine three-torus in $A'$.
The three parameters $h,j,k$ range independently over $\R/\Z$.
In this table the two $x$ coordinates come first.
\begin{center}
\begin{tabular}{@{}cccr@{}}
\toprule
period & $(x_1,x_2,y_1,y_2,x_3,y_3)$ & subgroup & order\\
\midrule
$Ul$ & $(h,j,0,0,k,0)$ & $\langle r,w\rangle$ & 8\\
$Vl$ & $(h,h,0,j,k,0)$ & $\langle r^2,w\rangle$ & 4\\
$Wl$ & $(0,0,h,j,k,0)$ & $\langle r\rangle$ & 4\\
$Ut$ & $(h,j,1/2,0,0,k)$ & $\langle s\rangle$ & 4\\
$Vt$ & $(h,h,0,j,0,k)$ & $\langle w\rangle$ & 2\\
$Wt$ & $(0,1/4,h,j,1/8,k)$ & $\langle rs\rangle$ & 2\\
\bottomrule
\end{tabular}
\end{center}
Substitution into \eqref{action} shows that the indicated subgroups
preserve the tori and their orientations. For example $s$ on the
fourth row sends $(h,j,k)$ to $(j+1/2,h,-k)$ and $rs$ on the last
row sends it to $(h+1/2,-j-1/2,-k)$. In each row the indicated
form restricts to $dh\,dj\,dk$ and the other five vanish.
The oriented quotient by the indicated subgroup maps to $X$.
Consequently the period of any pullback on that row is divisible
by the order displayed. This argument requires no embedding of the
quotient cycle.

The resulting rectangular sublattice has index $2^{11}$.
Poincar\'e duality makes the pairing downstairs unimodular on
the free quotient. Its pullback has determinant $16^6$, so the
actual index is $\sqrt{16^6/4}=2^{11}$ as well.
\end{proof}

\begin{corollary}\label{plane}
For $\Omega=dz_1dz_2dz_3$ put
\[
 \gamma=\Re\Omega=Ul-5a^2Wl-bVt,\qquad
 \eta=a\sqrt5\,\Im\Omega=5a^2Vl+bUt-5a^2bWt .
\]
Then $P_{A'}=\Z\gamma\oplus\Z\eta$ and
$\pi^*P_X=8\Z\gamma\oplus4\Z\eta$. If $\pi^*c=8h\gamma+4j\eta$,
\[
 z_X(c)^2=8\sqrt5\,M\left(h^2+\frac{5a^2}{4}j^2\right).
\]
\end{corollary}
\begin{proof}
The two coordinate supports are disjoint and each has gcd one
since $(5a^2,b)=1$. This proves saturation upstairs. The $Ul$
coordinate forces the first multiplier to be divisible by eight.
The $Vl,Ut$ coordinates force the second to be divisible by four,
and these conditions suffice by Proposition~\ref{periods}.
Upstairs $i\int\Omega\overline\Omega=8\sqrt5\,M$. The periods
against the real and imaginary parts have the same modulus and
differ by a factor of $i$ up to sign. Thus
$z_{A'}(r_0\gamma+s_0\eta)^2=2\sqrt5\,M(r_0^2+5a^2s_0^2)$.
Pullback multiplies squared central charge by 16. The stated
formula follows and $5a^2/4>1$ gives the unique shortest direction.
Every independent second vector has $j\ne0$, with equality in
the lower bound at $(0,\pm1)$. This proves both parts of \eqref{q}.
\end{proof}

\paragraph{Varying the point at fixed charge.}
The lattice problem above fixes the complex structure. The
attractor test fixes the charge and varies the complex structure
\cite[Theorem 2.5.1]{Moore}, \cite[\S2]{MM}. To check the latter
directly, use the common marking by the real coordinates. In them
the affine action \eqref{action} is independent of $\tau,\tau'$,
so in particular the charges along an interleaved sequence live in
a single marked cohomology group.

Fix $(\tau_0,\tau'_0)$ and a nonzero $c$ in its extreme plane.
Write $\pi^*c=C\Omega_0+\overline{C\Omega_0}$ and put
\[
 w=\frac{\tau-\tau_0}{\tau-\bar\tau_0},\qquad
 w'=\frac{\tau'-\tau'_0}{\tau'-\bar\tau'_0}.
\]
The normalized period for this transported charge satisfies
\begin{equation}\label{disk}
 \frac{z_{\tau,\tau'}(c)^2}{z_{\tau_0,\tau'_0}(c)^2}
   =\frac{|1+(C/\bar C)w^2w'|^2}
          {(1-|w|^2)^2(1-|w'|^2)}.
\end{equation}
Indeed on each factor wedging the varying one-form with the two
fixed one-forms gives the factors $\tau_0-\tau$ and
$\bar\tau_0-\tau$, and
$1-|w|^2=4\Im\tau\Im\tau_0/|\tau-\bar\tau_0|^2$.
The degree of the cover cancels in the ratio.

The right side increases strictly along every nonconstant
radial segment from the origin. To see this, put $x=|w|^2$,
$y=|w'|^2$, $f(t)=t/(1-t)$. Under simultaneous radial scaling,
half the derivative of the logarithm with respect to logarithmic
radius is at least
\[
  2f(x)+f(y)-3f(x\sqrt y)>0
\]
away from the origin. The bound follows by taking the most
negative phase in the numerator. The strict inequality follows
from convexity, $(2x+y)/3\ge(x^2y)^{1/3}\ge x\sqrt y$,
and $0\le x,y<1$. Thus the original point is the unique stationary
point in the marked parameter space and a strict minimum.
These are all local complex-structure directions. Indeed the two
derivatives of the period line have independent $(2,1)$ components,
one varying the first two factors and the other the third, and
$h^{2,1}=2$ by \cite[Lemma 3.2]{Monti}. Contraction with the volume
form identifies $H^1(T_X)$ with $H^{2,1}$.
This verifies the isolated minimum condition. It makes no assertion
about the existence of a quantum state of the specified charge.

\paragraph{The rank-two locus in this family.}
Here is a direct check of the arithmetic questions of
\cite[\S8.2]{Moore} within the marked family. It uses no
conjectural period comparison.

\begin{proposition}\label{cm}
Allow arbitrary $\tau,\tau'$ in the upper half-plane in \eqref{action}.
Then $\operatorname{rank}P_X=2$ precisely when $\tau,\tau'$ belong
to a common imaginary quadratic field $K_0$. In that case the full
projective period field is $K_0$, all defined ratios from rational
cycles lie in $K_0$, and $X$ with the norm polarization below has
a model over a finite abelian extension of $K_0$.
\end{proposition}
\begin{proof}
The pullback identifies the rational cohomology with the rational
invariants. In the basis of Proposition~\ref{periods} the volume
line has projective coordinates
\[
 (1,\tau,\tau^2,\tau',\tau\tau',\tau^2\tau').
\]
At rank two a generator is a complex combination of two rational
vectors. Thus the six coordinates span a space over $\Q$ of
dimension at most two. Since $1,\tau$ are independent,
$\tau^2,\tau'\in\Q+\Q\tau$, as required. Conversely write the
displayed vector in the basis $1,\sqrt{-d_0}$ of $K_0$ over $\Q$.
The two rational coefficient vectors span the extreme plane.
This also gives the asserted field of ratios since rational basis
changes preserve the field of all projective coordinates.

For either elliptic factor of CM order $\mathcal O$, start with a
model over $K_0(j)$. The field cut out by the mod-four representation
modulo the units of $\mathcal O$ is abelian over $K_0$, by the
ray class theorem for orders \cite[Theorem 1.4]{BC}. Over that
field the action on four-torsion is through $\mathcal O^\times$.
These units are defined there by their action on differentials
and act faithfully on four-torsion. Indeed a nonidentity unit
differs from $1$ by an endomorphism of degree at most four.
Twisting by the inverse unit character makes all four-torsion
rational \cite[\S5.3.2]{BC}. Use the compositum of the two ray
fields. Then the chosen translations and the quotient are defined
there. If $L_0$ is the product of the origin polarizations, the
ample bundle $\bigotimes_{g\in H}g^*L_0$ has a permutation
linearization and descends along the free quotient. This is the
norm polarization.
\end{proof}

For this polarization any moduli coordinates defined over $\Q$
therefore generate, after adjoining $K_0$, a subextension of an
abelian extension of $K_0$. This gives the Galois condition for
these coordinates with $K_0$ as the chosen period field. The
model field may even be made normal over $\Q$ by adjoining its
complex conjugate, still abelian over $K_0$. A change of the least discriminant under conjugation as in
\cite{II} addresses a different question. We return to the
quantifiers and the choice of period coordinates in Section~\ref{scope}.

\paragraph{An independent six-factorization argument.}
There is a weaker route that uses only transfer. Let $d$ be the
least positive multiplier for descent of $\gamma$. Since $d\mid16$
there are at most five possibilities. The descended class is
primitive, as divisibility would contradict primitivity upstairs
or minimality of $d$. Take $p_i=2,3,7,11,13$ in that order and set
\[
 M=(p_1\cdots p_5)^n,\quad
 a_j=(p_1\cdots p_j)^n,\quad b_j=M/a_j\qquad(0\le j\le5).
\]
For each $n$ two of these six factorizations have the same $d$ and
hence the same squared charge $2\sqrt5\,Md^2/16$. One fixed pair
of indices recurs infinitely often. Their ratios $\log a_j/\log M$
are distinct constants. Together with \eqref{slope} this already
suffices for a primitive-charge obstruction along a subsequence.
The argument alone does not identify shortest charges. Corollary~\ref{plane}
gives $d=8$ for all six, at every $n$.
\section{Recovering the elliptic curves over the ground field}
The height estimate needs a good covering product over a controlled
extension of \emph{each} field of definition. A separate splitting
field chosen without such control for each conductor would only give
a bound depending on the fiber.

\begin{lemma}\label{aut}
For any form $Y/F$ both $j(E)$ and $j(E')$ belong to $F$.
The geometric automorphism group of $X$ consists of sixteen translations
modulo the deck transformations, acts trivially on the volume line,
and is defined elementwise over any field defining the presentation
with full four-torsion on the factors.
\end{lemma}
\begin{proof}
On the universal affine cover the translations in the fundamental
group are exactly the elements having finite conjugacy class.
Translations have finite orbit under holonomy. Conjugating an
element with linear part $g\ne1$ by the translation lattice changes
its translation part through the infinite image of $1-g$ on that
lattice. Hence any isomorphism lifts to the translation cover $A$.
A biholomorphism of compact complex tori is affine, as its derivative
is periodic. Its linear part intertwines the two holonomy groups.

The central involution $r^2$ in the linear group recovers $E'$ and
$B_0$ as its connected positive and negative eigensubtori.
For the four reflections on $B_0$, the positive eigencurves are two
axes isomorphic to $E$ and two diagonals isomorphic to
$E/\langle 1/2\rangle$. Indeed the kernel defining $B_0$ intersects
each axis trivially and lies on each diagonal. The two types have
distinct endomorphism orders, of conductors $a$ and $2a$, since
the latter lattice is homothetic to $\Z+2au\Z$.
These descriptions use the group law after translating the origin.

Compare the presentation with any conjugate over $F$. The
isomorphism to the form can be taken over $\Qbar$ by finite
presentation. The conjugate cover has the same translation-cover
property since its deck action has faithful linear part. The
eigensubtori are transported by conjugation, which preserves
endomorphism orders. Thus the two types cannot be exchanged,
and the conjugates of both elliptic curves are isomorphic to the
original curves. This proves the assertion about $j$.

For an automorphism of $X$, preservation of the two reflection
classes implies that the induced automorphism of $\Dih$ is inner.
Indeed $r$ goes to $r^{\pm1}$ and $s$ to $r^{2k}s$. Composing
the lift with a deck transformation, we can assume its linear
part centralizes the group. It is scalar on each of the two
inequivalent irreducible blocks. Restriction to an axis and to
$E'$ makes these scalars units of imaginary quadratic orders in
$K$, hence signs. On $A$ the deck group maps faithfully to the
linear group, so the adjusted lift commutes with the affine deck
transformations as well. The shift of order four in $r$ forces
the sign on $E'$ to be positive. Composition with $r^2$ absorbs
the other sign.

It remains to count translations. Lift a translation vector to
$(t_1,t_2,t_3)$ on $A'$. Its differences from its linear transforms
under $r,s$ must lie in $\langle w\rangle$. Equivalently
\[
 2t_1=2t_2=2t_3=0,\qquad t_1+t_2\in\{0,1/2\}.
\]
There are $4\cdot2\cdot4$ choices upstairs and two lifts per translation. No further identifications occur since the deck group
on $A$ has no nonidentity translations. This proves the assertions
and recovers \cite[Theorem 5.1]{Monti} here.
\end{proof}

For a finite extension $B/F$ write
$\delta(B/F)=[B:\Q]^{-1}\log N_{B/\Q}\mathfrak D_{B/F}$ for the
normalized log norm of the relative different.
\begin{lemma}\label{aux}
There is an extension $B/F$ with $\delta(B/F)$ bounded independently
of $F,a,b,Y$ on which one can choose the presentation \eqref{action}
with everywhere good covering product and rational four-torsion.
The given form becomes isomorphic to this presentation over a
Galois extension $L/B$ of degree $m\mid16$.
\end{lemma}
\begin{proof}
Fix once and for all a number field $H_0\supset K$ over which
$E_u$ has a model $E_0$ with everywhere good reduction. This uses
integrality of CM $j$ and the potential good reduction criterion
\cite[\S11]{Cox}, \cite[Ch.~VII]{Silv}. One can take an extension killing finite inertia
simultaneously, for instance by adjoining full 3- and 5-torsion
and using at each place one of these primes away from its residue
characteristic. A principal congruence kernel modulo an odd prime
in the corresponding integral linear group is torsion-free.

Over $U_0=FH_0$ choose curves with the two $j$-invariants of
Lemma~\ref{aut}. For either such curve $D$,
$\Hom^0_{\Qbar}(D,E_0)$ is a one-dimensional $K$-space by
postcomposition, since the CM lattices are commensurable up to
homothety. All endomorphisms of $E_0$ are rational over $U_0$ by
the faithful action on differentials and $K\subset U_0$.
Consequently the Galois action on this line is $K$-linear with
finite image (a basis is defined over a finite extension). It is
a character with values in $\{\pm1\}$. Twisting $D$ by this
character makes a nonzero isogeny to $E_0$ rational over $U_0$.
Thus the twisted model has everywhere good reduction by the
N\'eron--Ogg--Shafarevich criterion. This choice concerns only
the auxiliary curves.

Adjoin their four-torsion to $U_0$ to obtain $B$. Then
$[B:U_0]\le|\mathrm{GL}_2(\Z/4)|^2=96^2$ and the extension is
unramified away from 2. We record the uniformity explicitly.
The discriminant of $\OO_F\otimes_\Z\OO_{H_0}$ bounds the product
of the relative discriminants of the field factors, including $U_0$.
Hence $\delta(U_0/F)\le\log|\operatorname{disc}(H_0)|$.
At a place of $B$ above 2 with relative ramification index $e_v$
the different exponent is at most $e_v-1+v_B(e_v)$ with integral
valuation. Indeed, after removing the unramified part, the different
is generated by the derivative of an Eisenstein polynomial at a
uniformizer \cite[Ch.~III, Remark 1 after Proposition 13]{Serre}. The nonzero terms have distinct
valuations modulo $e_v$, and the leading term gives the bound.
Since $e_v\le96^2$, the two terms are at most $v_B(2)$
and $\lfloor\log_2(96^2)\rfloor v_B(2)$ respectively.
Taking normalized log norms gives
\[
 \delta(B/U_0)\le (1+\lfloor\log_2(96^2)\rfloor)\log 2 .
\]
Differents are transitive. Finally all the automorphisms are
$B$-rational, so the cocycle comparing the presentation with $Y_B$
is a homomorphism to $(\Z/2)^4$. Take its kernel field for $L$.
\end{proof}
\section{The integral volume line}\label{height}
Moore discusses the relative dualizing sheaf and a derived
pushforward \cite[\S13.3]{Moore}. We specify the integral structure
used here. We take global top forms, without a contribution from
higher cohomology to the determinant. This choice is part of the
statement of the theorem. For closely related constructions see
the divisorial weights of Musta\c t\u a--Nicaise
\cite[\S4.2.3 and Proposition 4.2.4]{MN}, and, for curves, the
canonical lattice of Eriksson--Halle--Nicaise
\cite[Proposition 4.2.1 and Definition 4.2.3]{EHN} and the integral
trace and pullback of Cais \cite[Proposition 4.5]{Cais}.

\begin{definition}\label{defheight}
Let $V/F$ be smooth, projective and integral of dimension three,
allowing an extension of constants. In $H^0(V,\omega_{V/F})$ take
the module $M_V$ of forms integral at every vertical prime divisor
on every normal proper flat integral model over $\OO_F$. We test
membership in the relative dualizing sheaf at the divisor. More
precisely, for $p:\mathcal V\to S=\operatorname{Spec}\OO_F$ use
$\omega_{\mathcal V/S}=\mathcal H^{-3}(p^!\OO_S)$, with the
usual Verdier identification with $\Omega^3$ on the generic fiber.
We need its stalks only on the regular locus, where $p$ is a local
complete intersection of virtual dimension three and
$p^!\OO_S=\omega_{\mathcal V/S}[3]$. When the generic space is
one-dimensional over $F$, write $\vol(V/F)$ for its normalized
Arakelov degree, with
\[
 \|\alpha\|_\sigma^2=2^{-3}i\int_{V_\sigma}\alpha\wedge\bar\alpha,
 \qquad
 \vol(V/F)=
 \frac{\log\#(M_V/\OO_F\alpha)-\sum_{\sigma:F\hookrightarrow\C}
            \log\|\alpha\|_\sigma}{[F:\Q]}
\]
for any nonzero $\alpha\in M_V$. We use the matching product
normalization for stable Faltings height $\hs$ on abelian varieties.
\end{definition}
The degree is independent of the section by the product formula.
At a good abelian model the top forms are the determinant of the
invariant differentials. In particular this normalization is additive
on products. A common constant change of metric shifts heights by
a constant and preserves the slope results. The constant matters
in a strong law.

\begin{lemma}\label{div}
The module $M_V$ is a full $\OO_F$-lattice. On any regular proper
flat model $\mathcal V$ it equals
$H^0(\mathcal V,\omega_{\mathcal V/S})$.
For finite \'etale maps of smooth projective integral generic fibers,
pullback and trace preserve the respective modules.
\end{lemma}
\begin{proof}
\emph{The local pullback.}
For a dominant generically finite morphism $f:U\to W$ between
regular open pieces of flat models of the same relative dimension,
the fundamental class $\OO_U\to f^!\OO_W$ gives
\begin{equation*}
 f^*\omega_{W/S}\longrightarrow f^!\omega_{W/S}
          \simeq\omega_{U/S}.
\end{equation*}
Indeed $f$ is a complete intersection of virtual dimension zero
\cite[Definition 2.2, Proposition 2.3 and Remark 2.5]{CR}.
Tensor by the pulled-back invertible sheaf and apply transitivity
of duality \cite[Tag 0ATZ]{Stacks}. This is ordinary pullback on
the generic \'etale locus, by the smooth transitivity formula with
relative dimension zero for $f$ \cite[(7.2.1), Theorem 7.2.4]{NSa}.
The construction is local and requires no properness of $f$.

\emph{Finiteness and spanning.}
Fix a normal projective model $\mathcal Z$ by normalizing a
projective closure. The module is contained in the global sections
of the reflexive hull $\omega_{\mathcal Z/S}^{\vee\vee}$, since
these sections are tested in codimension one and the form is regular
at horizontal primes \cite[Tag 0EBJ]{Stacks}. Properness gives
finiteness. Conversely, after multiplying any generic global form
by a nonzero element of $\OO_F$, it extends to a section of
$\Omega^3_{\mathcal Z/S}$ by localization of global sections.
At a test divisor of any other model the rational map to $\mathcal Z$
extends over its DVR by properness and then to a regular open
neighborhood by finite presentation. Pull back these K\"ahler
differentials. Each local term is $g\,du_1\wedge du_2\wedge du_3$.
If the wedge is nonzero generically, the $u_i$ give a dominant
generically finite map to $\mathbb A^3_S$ by characteristic zero.
The local pullback just proved makes the wedge integral in the
dualizing line. Terms vanishing generically do not affect the
rational form. Thus the same multiple passes every test.

\emph{Regular models.}
On a regular model a form passing all the tests extends by normality,
as the dualizing sheaf is invertible and horizontal primes present
no obstruction. For the converse apply the local pullback to the
rational map from any test model to the given regular proper model,
defined near the test point as above.

\emph{Divisors and finite maps.}
The test DVRs are exactly the discrete valuation rings
of $F(V)$ above finite places whose residue fields have transcendence
degree three over the finite residue field. One direction follows
from the dimension formula. Conversely take a center on a normal
projective model, obtained by normalizing a projective closure.
On an affine neighborhood of the center write three units of the
valuation ring with algebraically independent residues as $f_i/g_i$.
Here $v(f_i)=v(g_i)\ge0$. For a rational prime $p$ below the center
choose $N$ with $v(p^N)>v(g_i)$ for each $i$. Blow up the ideals
$(f_i,g_i,p^N)$ successively, using their pullbacks. The ideals
extend globally by schematic closure of their vanishing subschemes
inside the thickened fiber cut out by $p^N$. These modifications
preserve the generic fiber. On the $g_i$ charts the ratios are
regular at the new center. After normalization the center therefore
has residue transcendence degree three, hence codimension one.
Its DVR is dominated by, and so equals, the given valuation ring.
Two realizations of this DVR in the same function field yield
isomorphic neighborhoods after shrinking. The identity of local
rings spreads to morphisms in both directions by finite presentation.
Their restrictions are inverse by separatedness and agreement at
the generic point. Thus the dualizing stalks agree inside the
generic line over the function field.

For a finite \'etale map of the generic fibers, restriction and
extension of valuations preserve these conditions. The value groups
have finite index and the residue field extensions are finite.
Normalize a downstairs model in the upstairs function field.
Its generic fiber is the given upstairs variety by normality.
The normalization is finite by excellence. Over a test DVR $R$
its integral closure $D$ is semilocal and finite free over $R$.
The localizations at the maximal ideals of $D$ are exactly the
upstairs test rings above $R$. We may shrink about the downstairs
test point so that the finite map is flat and both models are
regular, since the entire fiber consists of regular points and
the finite map is closed.

Finite duality on that neighborhood, localized at the test point,
identifies
\[
 \omega_D=\Hom_R(D,\omega_R)
\]
with trace given by evaluation at $1$. Under the generic \'etale
trace pairing the pullback of $\alpha$ is
$x\mapsto\Tr_{D/R}(x)\alpha$ \cite[Tags 0AX4, 0DWM, 0BW0]{Stacks}.
This is integral when $\alpha\in\omega_R$. In the other direction
integrality at all maximal ideals gives membership in the entire
module, so evaluation at $1$ is integral as well. No division by
the degree is involved, even at wild primes.
\end{proof}

\begin{proposition}\label{sandwich}
With the fields of Lemma~\ref{aux}, let $M_{A'}$ denote the
lattice over $\OO_B$ on the good model. The module $M_Y$ is
computed over $\OO_F$ throughout. There is a $B$-linear isomorphism
$T$ from the volume line of $Y$ extended to $B$ to that of $A'$.
Writing $\Lambda=\OO_B T(M_Y)$, one has
\begin{equation}\label{incl}
 eM_{A'}\ \subseteq\ \Lambda\ \subseteq\
 m^{-1}\mathfrak D_{B/F}^{-1} M_{A'},\qquad e=16 .
\end{equation}
With the metric of Definition~\ref{defheight} this gives
\begin{equation}\label{signed}
 -\log4\ \le\ \vol(Y/F)-\hs(A')\
 \le\ \log(4m)+\delta(B/F).
\end{equation}
\end{proposition}
\begin{proof}
Over $L$ compose the geometric cover with an identification of
the quotient with $Y_L$. Pullback on top forms descends to $T$
over $B$, because any two identifications differ by a
volume-preserving automorphism. At each embedding its operator
norm is $\sqrt e=4$ by integration. In particular this descent
of the map of lines requires no descent of the covering morphism.

Regard $A'_L$ as an $F$-variety. Its good model over $\OO_L$ is
regular also when viewed over $\OO_F$. By transitivity of duality
and Lemma~\ref{div}, its module relative to $\OO_F$ is
$\mathfrak D_{L/F}^{-1}M_{A'}\OO_L$. The map $A'_L\to Y$ is finite
\'etale, as is the projection $A'_L\to A'_B$. Here and below
these maps are between varieties over $F$. In particular we do
not assume an \'etale map of integral models. Pullback first gives
\[
 T(M_Y)\subseteq\mathfrak D_{L/B}^{-1}\mathfrak D_{B/F}^{-1}
                        M_{A'}\OO_L .
\]
Trace to $A'_B$ over $F$ preserves integrality by Lemma~\ref{div}.
Since $T$ is defined over $B$, this gives
$mT(M_Y)\subseteq\mathfrak D_{B/F}^{-1}M_{A'}$, and the same
inclusion after taking the $\OO_B$-span.

For the reverse estimate trace directly to $Y$. Geometric trace
on top forms is $eT^{-1}$ over $L$ since trace after pullback
multiplies by $e$. Also
$\Tr_{L/B}(\mathfrak D_{L/F}^{-1})=\mathfrak D_{B/F}^{-1}$.
Indeed restriction of $\OO_F$-linear functionals from $\OO_L$
to $\OO_B$ is surjective since $\OO_L/\OO_B$ is torsion-free
over $\OO_F$. Thus
\[
 \Tr_{B/F}\!\left(eT^{-1}
 (\mathfrak D_{B/F}^{-1}M_{A'})\right)\subseteq M_Y.
\]
Localize at a finite prime of $F$ and take a basis $y$ of $M_Y$
there. For any $v\in M_{A'}$ write $eT^{-1}v=b\,y$.
The inclusion says that $\Tr_{B/F}(b\,\mathfrak D_{B/F}^{-1})$
is integral at this prime. By biduality $b$ lies in the corresponding
localization of $\OO_B$. Applying $T$ proves the lower inclusion of
\eqref{incl} at every prime.

Normalized degree is unchanged by scalar extension of a metrized
lattice. With the upstairs metric on $\Lambda$ it gives
$\vol(Y/F)=\widehat{\deg}_{\rm norm}\Lambda+\log4$.
The two sides of \eqref{incl} change $\hs(A')$ by $-\log e$ and
$\log m+\delta(B/F)$ respectively, proving \eqref{signed}.
\end{proof}

\begin{remark}\label{sharper}
The upper inclusion improves to
\[
 \Lambda\subseteq \frac1{\gcd(m,4)}\mathfrak D_{B/F}^{-1}M_{A'}.
\]
To prove this, complete $L/B$ at a pair of finite places and write
$L'/B'$ for the local extension. Its decomposition group $G$ is
elementary abelian of exponent dividing two. Denote the different
exponent and ramification index by $d,e'$ and normalize each
valuation to take value one on a uniformizer of its own field.
Hilbert's different formula \cite[Ch.~IV, Proposition 4]{Serre}
gives
\[
 \frac d{e'}=\frac{2}{|G|}\sum_{\substack{B'\subsetneq J\subseteq L'\\
                                      [J:B']=2}}
          \frac{d(J/B')}{e(J/B')}.
\]
Indeed subtract the formula for $L'/J$ from that for $L'/B'$.
By transitivity the difference, divided by $e'$, is the displayed
summand. Each nonidentity element of $G$ occurs in $|G|/2$
differences, since that many characters are nontrivial on it.
For the trivial group both sides vanish.

A ramified quadratic subfield satisfies
$d(J/B')\le1+2v_{B'}(2)$ by the bound in Lemma~\ref{aux}.
The unramified terms vanish and there are at most $|G|-1$ terms.
It follows that $d/e'<2v_{B'}(2)+1$. Thus
\[
 \mathfrak D_{L'/B'}^{-1}\cap B'
  =\mathfrak p_{B'}^{-\lfloor d/e'\rfloor}
  \subseteq\tfrac14\OO_{B'}.
\]
After division by a local generator of $\mathfrak D_{B/F}^{-1}M_{A'}$,
the pullback inclusion in the proof of Proposition~\ref{sandwich}
puts each coefficient of $T(M_Y)$ in this intersection.
Intersecting the resulting bound with \eqref{incl} gives the gcd
above. The upper bound in \eqref{signed} becomes
$\log(4\gcd(m,4))+\delta(B/F)$.
\end{remark}

\begin{remark}\label{fixed}
Over a specified field $F$ with good presentation and all four-torsion
rational we may take $B=F$. Thus the difference in \eqref{signed}
has absolute value at most $\log16$ by Remark~\ref{sharper}. For fixed presentation and
field the possible differences form a finite subset of $\Q\log2$.
Indeed \eqref{incl} permits changes only at primes above 2 and
bounds each valuation. For varying fields we use the uniform bound,
without inferring finiteness. No regular model of the quotient at 2
has been assumed or constructed.
\end{remark}
\section{Heights at a common minimum}\label{slopes}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Proposition~\ref{sandwich} and Lemma~\ref{aux} give \eqref{uniform}.
For $E$ the conductor is $a$. For $E'$ the modulus satisfies the
primitive quadratic equation $5a^2(\tau')^2+b^2=0$ of discriminant
$-20M^2$. Thus the last conductor is $M$, since $-20$ is the
fundamental discriminant of $K$.

Let $h_f$ denote stable elliptic height for the order of conductor
$f$ in $K$. It is constant on its class group by CM conjugacy.
The Nakkajima--Taguchi formula \cite{NT}, in the form of
\cite[proof of Lemma 1]{Hab}, gives
\begin{equation}\label{nt}
 h_f-h_1=\tfrac12\log f-\tfrac12\sum_{p^j\parallel f}
 \frac{1-\chi(p)}{p-\chi(p)}
 \frac{1-p^{-j}}{1-p^{-1}}\log p,
 \qquad \chi(p)=\left(\frac{-20}{p}\right).
\end{equation}
Each summand is $O((\log p)/p)$. The contribution of $p\le\log(3f)$
is $O(\log\log(3f))$ by the usual prime sum estimate. Above this
cutoff use $\sum_{p\mid f}\log p\le\log f$. For fixed support the
whole correction is bounded. Now $\hs(A')=2h_a+h_M$, proving
\eqref{slope}. The assertion for $q_2$ follows by \eqref{q} since
$\tfrac12\log q_2=\tfrac12\log M+\log a+\tfrac12\log(10\sqrt5)$.
\end{proof}

\begin{remark}
The logarithmic secondary error for $q_2$ can actually occur.
Take $a=M$ the product of all inert primes $p\le x$, and $b=1$.
The prime number theorem in progressions gives
$\log M\sim x/2$ and
$\sum_{p\mid M}2\log p/(p+1)\sim\log x$ by partial summation.
All three conductors are $M$. Thus \eqref{nt} and \eqref{uniform}
give, uniformly over forms and fields,
\[
 \vol(Y/F)-\tfrac12\log q_2(X_{M,1})
   =-\big(\tfrac32+o(1)\big)\log\log M.
\]
In particular the uniform estimate for $q_2$ cannot have bounded
additive error without some restriction on conductors.
\end{remark}

\begin{corollary}\label{rows}
The set of limiting values of $\vol/\log q$ as $M\to\infty$ is
$[1/2,3/2]$. There are rows of pairwise nonisomorphic threefolds
with the same $q$ in each row on which these ratios become dense
in this interval, uniformly in the choices of forms and fields.
\end{corollary}
\begin{proof}
The bounds follow from $1\le a\le M$. For sufficiently large $n$
choose $n$ distinct primes in $(2^n,2^{n+1})$ by the prime number
theorem. Use their product $M_n$ and its $n+1$ prefix products
$a_j$, including the empty one, with $b_j=M_n/a_j$. Then
$\log M_n=n^2\log2+O(n)$ and $\log a_j=jn\log2+O(n)$ uniformly.
The ratios are $1/2+j/n+O(1/n)$ by Theorem~\ref{main}.
The second successive squared minimum distinguishes all entries
of the row since it is invariant under complex isomorphism.
\end{proof}

\section{Consequences for height and entropy laws}\label{laws}
For a sequence with $z\to\infty$ let $S$ denote a positive entropy,
so that for a state count $N$ it would be $\log N$ in natural units.
We use the following limits from \cite[(2.4), (2.7)--(2.8), (3.1)--(3.2)]{MM},
retaining just the leading consequence of their strong entropy law.
\begin{align*}
 \mathrm{WSV}:&\quad \log S/\log z^2\longrightarrow1,
 &\mathrm{SSV}:&\quad S\sim\pi z^2,\\
 \mathrm{WH}:&\quad h/\log S\longrightarrow\kappa,
 &\mathrm{SH}:&\quad \exp(h/\kappa)=S+o(z^2).
\end{align*}
A single $\kappa>0$ is required along a sequence. The two height
laws may have different constants. We address ordinary limits here.
Separate liminf and limsup versions need separate tests.

\begin{theorem}\label{incomp}
Interleave the two rows of the table in Section~1 as $M=2^n\to\infty$,
taking a minimizing charge on each fiber and $h=\vol$. For every
choice of fields and forms, WH and WSV cannot both hold. SH and
SSV cannot both hold either.
\end{theorem}
\begin{proof}
The first pair of limits gives $h/\log z^2\to\kappa$ by multiplication.
In the second pair the error in SH is $o(S)$, so taking logarithms
gives $h=\kappa\log S+o(1)$, with the same implication.
The two subsequential limits in Theorem~\ref{main} are different.
\end{proof}

WSV alone permits $S/z^2\to0$, so it cannot replace SSV in the
second argument. On a fixed fiber one can do with less. If
$\alpha,\beta$ is a basis of $P_X$, the classes $n\alpha+\beta$
are primitive and $z\asymp n$. The height is bounded for all
forms over all fields by \eqref{uniform}. Thus unbounded entropy
would exclude WH there, and $\limsup S/z^2>0$ would exclude SH.
Neither growth assertion is established here for quotient states.

\paragraph{Scope of the charge convention.}
There is a topological check for untwisted complex $K$-theory.
The degree-three Chern character with Bott normalization identifies
$K^1(X)/\mathrm{tors}$ with $H^3(X,\Z)_{\tf}$ in this example.
Indeed $H^1(X,\Z)=0$ and $H^5(X,\Z)$ is torsion. In the
Atiyah--Hirzebruch spectral sequence \cite{AH,MMS} the only possible
differential entering degree three is $d_3$ from degree zero,
which vanishes on the unit and its Bott translates. The outgoing
$d_3$ is rationally zero and lands in torsion-free $H^6$.
Thus the degree-three edge quotient is all of $H^3$, with only
torsion in the higher filtration. Its rational identification has
factor one by the suspended Bott generator on a three-cell.
The tangent bundle is rationally flat by the torus cover.
This calculation concerns zero twisting class. It provides no
state count and no prescription for torsion sectors.
\section{A protected index and a twist on the covering tori}\label{torus}
On the covering product use the primitive class $\gamma$ itself.
The distinction from $8\gamma$ is important. The index below is
defined by the formula in \cite[(2.1)--(2.6)]{CGMS}. Its physical
interpretation as the fourteenth helicity supertrace uses the
duality argument there and in \cite{Sen}. We do not assume an
equality between an index and an ungraded degeneracy.

\subsection{Charge conventions}
In the product frame with zero $B$-field take the circle transform
in the $x_i$ direction to be contraction plus exterior multiplication
by $d\widehat x_i$, with the orientation of the dual circle fixed
accordingly. Compare the Ramond--Ramond rule in \cite[(9)--(10)]{PK}.
Equivalently integrate against $\exp(dx_i\,d\widehat x_i)$ with
$dx_i$ moved to the front. Applied successively in order $1,2,3$
each $dx_i$ maps to $1$ and each $dy_i$ to
$J_i=d\widehat x_i\,dy_i$. The preceding transformed factors have
even degree. Thus
\[
 \gamma\longmapsto
 1-bJ_2J_3-bJ_1J_3-5a^2 J_1J_2 .
\]
Up to overall reversal these are positive D2 stacks and the
oppositely oriented D6 projection of \cite[\S2.3, (9)]{BLL}.
The signs in \cite[Appendix B]{CGMS} are suppressed subject to
preserving four supercharges. After permutation take their unsigned
multiplicities $(N_1,\ldots,N_5)=(5a^2,b,b,1,0)$. With $N_5=0$
their invariants reduce to
\[
 \ell_1=\gcd(N_1N_3,N_1N_4,N_2N_3,N_2N_4)=1,\qquad
 \ell_2=\gcd(N_1N_2,N_3N_4)=b ,
\]
and $\Delta=4N_1N_2N_3N_4=20M^2=z_{A'}(\gamma)^4$.
In particular the required condition $(\ell_1,\ell_2)=1$ holds.

The rectangular zero-field frame identifies the charge.
The deformation parameters of \cite[Appendix A, (A.6)--(A.7)]{CGMS}
vanish for a diagonal metric and zero two-form. Their direct
calculation for their example (2.7) uses generic deformations.
The general duality formula supplies no ungraded degeneracy at
this special point. We do not infer the absence of threshold
continua there.

\subsection{The size of the index}
Use formal variables $q,y$ in the Jacobi expansion
\[
 -\vartheta_1^2/\eta_{\rm Ded}^6
   =\sum_{k,j}\widehat c(4k-j^2)q^k y^j,\quad
 I(a,b)=\left|\sum_{s\mid b}s\,\widehat c(\Delta/s^2)\right|,
 \qquad \idx=\log I(a,b).
\]
Here $\eta_{\rm Ded}$ is the Dedekind eta function.
Sen \cite[(2.7)]{Sen} gives the asymptotic including the power
$\Delta^{-2}$. We give a direct coefficient proof and check
uniformity in our factorizations.

\begin{proposition}\label{index}
Uniformly in the admissible factorizations,
\[
 \idx=\pi\sqrt\Delta-2\log\Delta+o(1).
\]
For $M>1$ prime to 5, $I(1,M)>I(M,1)$.
\end{proposition}
\begin{proof}
Extracting coefficients of $y^0,y^1$ gives, with
$P(q)=\prod_{r\ge1}(1-q^r)^{-1}$,
\begin{align*}
 -\sum_{k\ge0}\widehat c(4k)q^k
  &=P(q)^6\sum_{j\in\Z}q^{j(j+1)},\\
 \sum_{k\ge0}\widehat c(4k-1)q^k
  &=P(q)^6\sum_{j\in\Z}q^{j^2}.
\end{align*}
Each series has positive weakly increasing coefficients by the
factor $(1-q)^{-1}$. In any fixed sector
$|\Im w|\le C\Re w$ in the right half-plane, as $w\to0$ and
$q=e^{-w}$, Poisson summation gives either theta sum asymptotic to
$\sqrt{\pi/w}$. Eta inversion gives
$P(e^{-w})\sim\sqrt{w/(2\pi)}\exp(\pi^2/(6w))$.
The sectorial estimate for each full series is therefore
\[
 \frac{w^{5/2}}{8\pi^{5/2}}\exp(\pi^2/w)\,(1+o(1)).
\]
The version of Ingham's theorem in \cite[Theorem 1.1, (1.4) and
Remark 2]{BJM} gives $[q^k]\sim e^{2\pi\sqrt k}/(16k^2)$ for both
series. Thus $|\widehat c(D)|\sim D^{-2}e^{\pi\sqrt D}$ for positive
$D\equiv0,3\bmod4$. In the divisor sum all arguments are divisible
by four and all signs agree. The terms with $s\ge2$ total at most
$O(M^2 e^{\pi\sqrt\Delta/2})$. This proves the asymptotic and the
strict inequality from the extra divisors at $b=M$.
For example $I(1,2)=200847440$ and $I(2,1)=200843376$.
\end{proof}

\paragraph{A different divisor weight.}
The distinction between the weights $s$ and $1/s$ in the
helicity and reduced curve-counting formulas is discussed in
\cite[\S4, (4.3)--(4.5)]{BKT}. For comparison, specialize the
reduced Donaldson--Thomas formula of
\cite[\S7.6, Conjecture E$'$]{BOPY} in the form
\cite[\S2.4, Conjecture 2]{OS} to Euler characteristic zero.
The diagonal entries $(5a^2,b,b)$ have elementary divisors
$(1,b,5a^2b)$ since the gcd of the pairwise products is $b$.
The allowed $s$ are the divisors of $b$, and the extra divisor
sum in the formula is one because the first elementary divisor
is one. Its absolute numerical prediction is therefore
$\sum_{s\mid b}s^{-1}|\widehat c(\Delta/s^2)|$.
For $(a,b)=(1,2)$ this gives $200844392$, distinct from $I(1,2)$.
This is a comparison of formulas. Primitivity of $\gamma$ does
not remove the higher divisors.

\subsection{How changing a model changes the answer}
For the torus take the sum of ordinary relative elliptic Faltings
heights over the specified field. We use the following consequence
of Silverman's minimal discriminant formula
\cite[Proposition 1.1]{SilvH}, \cite[(6.2)]{Bar}. For a potentially
everywhere good elliptic curve $D/F$,
\begin{equation}\label{excess}
 h(D/F)-\hs(D)=
 \frac{\log N_{F/\Q}\mathfrak D_{\min}(D/F)}{12[F:\Q]} .
\end{equation}
Indeed base change to good reduction kills the finite term, and
the archimedean average with all embeddings counted is unchanged.
We fix $\|dz\|^2=\Im\tau$ on $E_\tau$. The factor $(2\pi)^{12}$
inside the absolute modular discriminant in \cite[(6.2)]{Bar}
and the inverse power printed in \cite[(3.19)]{MM} differ by a
universal normalization. We use \eqref{excess} throughout, with
the actual stable height in the chosen metric. We make no claim
identifying other integral structures on a bad product model.
\begin{proposition}\label{tune}
On interleaving $(1,2^n)$ and $(2^n,1)$ with entropy $\idx$,
stable height satisfies neither WH nor SH. For every fixed
$\kappa>3/2$, there are fields and elliptic product models on
this same sequence satisfying both indexed laws with constant
$\kappa$.
\end{proposition}
\begin{proof}
Now $z^2=2\sqrt5\,M$ and $\idx\sim\pi z^2$, so the two stable
slopes prove the first assertion. For the second, start over
$H_0 K(j(E),j(E'))$, with $H_0$ as in Lemma~\ref{aux}. By the
ring class field theorem \cite[\S11]{Cox}, ramification over
$\Q$ is supported on a fixed finite set since all conductors
are powers of 2. The character twists in Lemma~\ref{aux} give
good models already over this field. Set
\[
 H=\hs(A'),\qquad x=\exp\big(2(\kappa\log\idx-H)\big).
\]
Then $x\to\infty$. Choose an unramified rational prime
$p\equiv1\bmod24$ with $p/x\to1$ by the prime number theorem
in progressions. Twist one factor by $p$. At 2 and 3 the twist
is locally trivial. At other places away from $p$ the unit twist
preserves good reduction. At each place over $p$ the discriminant
valuation rises from zero to six, still minimal since a decrease
would be by a positive multiple of twelve. The archimedean terms
in the discriminant formula depend only on the complex curves.
Thus the height increases by $\tfrac12\log p$, giving
$H+\tfrac12\log p=\kappa\log\idx+o(1)$. Exponentiation gives
SH since $\idx\asymp z^2$. WH follows as well.
\end{proof}

This construction uses the entropy as an input. It does not select
a preferred physical model. Moreover, even when helicity zero modes
reduce the trace to a signed count on a finite space
\cite[\S2]{DGMS}, its absolute value yields only a lower bound
on that dimension. On the quotient every pullback in
Proposition~\ref{periods} is divisible by two. In particular the
tuple for $8\gamma$ fails the coprimality test above.
The quotient has different supersymmetry, and cohomological transfer
gives no formula for its helicity trace.
\section{What the arithmetic statements decide}\label{scope}
We separate the rank-two assertions of \cite[\S8.2]{Moore} from
the additional height question. This section also clarifies the
role of a marking. None of the conditional inputs below enter the
proof of Theorem~\ref{main} or Proposition~\ref{cm}.

\paragraph{Full periods and special coordinates.}
The full projective period field is unchanged by rational changes
of basis. Projection onto a Lagrangian half of the cycles can
change the field. The following pointwise observation extends the
one-parameter argument following \cite[Theorem 8.1]{I}.

\begin{proposition}\label{pointwise}
At a rank-two point of a Calabi--Yau threefold with $h^{1,0}=0$,
one can choose an integral symplectic basis, depending on the
point, whose projected projective period vector is
$[1:0:\cdots:0]$. The resulting ratios are local coordinates on
the local deformation space.
\end{proposition}
\begin{proof}
Use Poincar\'e duality to identify the free homology and cohomology
lattices. Let $U$ be the rational extreme plane and $n=h^{2,1}$.
The cup form on $U$ is nondegenerate since the volume norm is
positive. Choose a rational line in $U$ and a rational Lagrangian
$W$ of its symplectic complement $U^\perp$. The line and $W$
together span a Lagrangian of dimension $n+1$. In its integral
saturation the lattice of $W$ is primitive. Use a basis of the
latter for the last $n$ cycles and extend first to the saturation
and then, by unimodularity, to a symplectic basis. The first cycle
pairs nontrivially with $\Omega$ and the other $n$ pair to zero.

The differentials of the ratios, up to a common nonzero factor,
are given by pairing the variation of the line in $H^{2,1}$
with $W$. This pairing has zero kernel. Indeed an element of
$H^{2,1}$ orthogonal to $W$ lies in $W_\C$, since it is already
in $U^\perp_\C$ and $W$ is Lagrangian there. A vector in $W_\C$
pairs to zero with its conjugate, whereas the Hodge--Riemann
form on $H^{2,1}$ is definite. Here $H^3$ is primitive because
$H^1=0$. The spaces have dimension $n$, and contraction with
$\Omega$ identifies infinitesimal deformations with $H^{2,1}$.
\end{proof}

\paragraph{The rank-two implications.}
For a fixed polarized moduli problem as in \cite{I}, assume its
Hypothesis 2 over $\Qbar$ and the inputs of its Theorem 8.1.
The following deductions are conditional on just those inputs.
By \cite[Theorem 3.1 and Corollary 5.1]{I} the rank-two form
of 8.2.2 holds with one embedding. By \cite[Theorem 8.1]{I}
the mirror bicubic at $-1/5832$ has rank two and a number-field
model, but its adapted special coordinate is transcendental.
Thus 8.2.1 fails for the adapted periods of
\cite[\S8.2, Remark 2]{Moore}, and the full projective period
column cannot be algebraic either. Even an arbitrary single
half-basis cannot work on every marked lift of this example,
by the winding argument following \cite[Theorem 8.1]{I}.
Proposition~\ref{pointwise} explains why allowing the half-basis
to change separately at every point gives a different assertion.

\paragraph{The field quantifier in 8.2.3.}
Fix the moduli embedding. Suppose the chosen periods are defined
over a number field $K_\gamma$ and a number field $F_\gamma$
defines the model and its moduli coordinates. Let $L$ be the
normal closure of $K_\gamma F_\gamma$ over $K_\gamma$. Base
change preserves the model and the same moduli coordinates.
Taking $\widehat K_\gamma=L$ makes
$K_\gamma\widehat K_\gamma/K_\gamma$ Galois, with no change of
embedding. Thus the implication with freely chosen fields is
automatic. The simultaneous demand for both number fields at
\emph{every} rank-two point already fails under the adapted
bicubic conclusion. If instead the fields are prescribed and
one restricts to points where both are number fields, the
normal-closure argument gives no such conclusion.
Proposition~\ref{cm} gives a stronger abelian result for the
specified full period field and the norm-polarized dihedral
moduli coordinates. The general question for intrinsic fields remains.

Requiring the condition for \emph{every} field of definition
would go too far. Start with any model field $F$ containing
$K_\gamma$. Choose an odd prime $\ell$ with
$\zeta_\ell\notin F$ and a rational prime $p$ unramified in $F$.
The same model exists over $F(\sqrt[\ell]{p})$. This extension
has degree $\ell$ over $F$ by Eisenstein, so it cannot contain
$\zeta_\ell$, whose degree over $F$ divides $\ell-1$ and exceeds
one. Thus it is not normal over $F$ or over $K_\gamma$. The construction uses a deliberate enlargement of the model field.

\paragraph{The height question.}
The geometric result singles out two different questions. The first
asks for a lower bound on actual quotient states even on one fixed
fiber. The second asks which integral line, including any higher
cohomology corrections, should enter a physical height. A comparison
with our lattice up to $o(\log M)$ in normalized degree would suffice
to transport the two distinct slopes. Neither question is settled by
the index calculation. The positive estimate involving $q_2$ suggests
testing both successive minima on other rank-two families.
It is a statement about an invariant of a lattice, whereas the
entropy in the original question is attached to one charge.

\appendix
\section{An integer-count obstruction over specified fields}\label{count}
This appendix and the next give separate implications with their
inputs stated explicitly. Neither is used in Theorem~\ref{main}.
The real exponential hypothesis below is contained in the complex
statement reported in \cite{Sch}. A $p$-adic statement alone would
not supply it.

\begin{proposition}
Assume that any $r$ rationally independent real numbers together
with their exponentials have transcendence degree at least $r$
over $\Q$. There is a big primitive sequence, with one specified
good presentation field per fiber, for which WH fails for every
choice of forms over those fields and every choice of integer counts
$N\ge1$ with $S=k_B\log N$ and fixed $k_B>0$. Both $k_B$ and the putative $\kappa$ are
common to every visit.
\end{proposition}
\begin{proof}
Take $X_{1,f}$ for $f=1,13,11,11^2,\ldots$, with fields as in
Remark~\ref{fixed}. Visit successively longer initial segments,
so each fiber recurs infinitely often. At step $n$ take a primitive
charge with $z>n$ as in Section~\ref{laws}. If WH held, its ratio
would be defined eventually. On each fixed fiber the heights lie
in a finite set. Convergence to a positive constant bounds $\log S$
there in absolute value. Only finitely many integer counts remain.
Some pair of height and count recurs infinitely often on that fiber,
so for each $f$ there are values
\[
 H_f=\kappa\log(k_B\log N_f),\qquad N_f>1 .
\]
Use $H_f$ for these threefold heights, reserving $h_f$ for elliptic
heights. By Remark~\ref{fixed}, $H_f=2h_1+h_f+r'_f\log2$ with
$r'_f\in\Q$. Both $11$ and $13$ are inert in $K$. By \eqref{nt},
for the prime powers in the list,
\[
 x_{p^j}=H_{p^j}-H_1=A_{p^j}\log p+r_{p^j}\log2,\qquad
 A_{p^j}=\frac j2-\frac{p(1-p^{-j})}{p^2-1},\qquad r_{p^j}\in\Q.
\]
The forms $x_{11},x_{13}$ are independent and
$v_{11}(A_{11^j})=1-j$ for $j\ge2$.

Put $y_f=\log(\log N_f/\log N_1)=x_f/\kappa$.
Start with the logarithms of the primes dividing
$2\cdot11\cdot13\cdot N_1N_{11}N_{13}$ and extend this independent
list by a maximal independent selection from $y_{11},y_{13}$.
The exponential of every entry is a rational function of the
listed prime logarithms or a rational number. The hypothesis makes
the list algebraically independent. In its polynomial ring the
relation $x_{11}y_{13}=x_{13}y_{11}$ is therefore an identity of
products of rational linear forms. Coprimality of $x_{11}$ and
$x_{13}$ forces $y_{11}=c x_{11}$ with $c=1/\kappa\in\Q^\times$.

It follows that $\log N_{11^j}/\log N_1=11^{c A_{11^j}}2^{c r_{11^j}}$
is algebraic. The hypothesis also makes every finite set of distinct
prime logarithms algebraically independent, hence independent over
$\Qbar$ as linear forms. An algebraic ratio of two nonzero logarithms
of integers greater than one must therefore be rational, by comparing their prime
exponents. Raising the displayed equality to a common denominator
now requires $c A_{11^j}\in\Z$, impossible for large $j$.
\end{proof}
The fields in this assertion are fixed before varying the charges.
The finite set argument would require additional justification
if arbitrary extensions were allowed at every visit.

\section{A principal maximal-order comparison}\label{principal}
Let $D=-d$ run over negative fundamental discriminants.
Choose $\epsilon_0\in\{0,1\}$ with $d=4m_0-\epsilon_0^2$ and put
\[
 w=(-\epsilon_0+i\sqrt d)/2,\qquad u_0=w+\epsilon_0,\qquad
 v=w/m_0=-1/u_0 .
\]
The product with parameters $(u_0,w,v)$ is isomorphic to $E_w^3$.
With $\Omega$ as before, the real part of
$(1-i\epsilon_0/\sqrt d)\Omega$ has coefficients
$(1,\epsilon_0,0,0,-m_0,-1,-1,0)$ in the order
$000,100,010,001,110,101,011,111$ of the $dy$ choices.
Indeed $u_0w=-m_0$ and $w^2=-\epsilon_0 w-m_0$.
This is a primitive charge with $z^2=\sqrt d$.

\begin{proposition}
Take any entropy sequence $S\sim\pi\sqrt d$, for instance the
numerical benchmark $\log|\widehat c(d)|$ from
the proof of Proposition~\ref{index}. Stable height on these cubes fails SH
along the full sequence. On any subsequence with
$\lambda(D)=L'(1,\chi_D)/L(1,\chi_D)=o(\log d)$ the following hold.
Stable WH holds with $\kappa=3/2$. For every fixed $\kappa>9$ there
are models over the respective Hilbert class fields, each the cube
of one elliptic curve, satisfying both laws for the additive elliptic
height. For each $\eta>0$ these positive conclusions hold outside
an exceptional set with $O_\eta(X^\eta)$ members up to $d=X$.
They hold on the full sequence if the nontrivial zeros of these
$L$-functions have real part at most $1-\varepsilon$ for some
fixed $\varepsilon>0$.
\end{proposition}
\begin{proof}
Write $\lambda(D)=L'(1,\chi_D)/L(1,\chi_D)$.
Chowla--Selberg in \cite[(3.23)--(3.25), (5.4)]{MM} gives
\[
 \hs(E_w^3)=\tfrac34\log d+\tfrac32\lambda(D)+C.
\]
SH would require $\lambda(D)=c_1\log d+c_2+o(1)$, contradicting
the two-sided oscillations in \cite[Theorem 4.1]{MM}. This is
the stable version of their discussion in Section~5.

If $\lambda(D)=o(\log d)$, stable WH follows by dividing by
$\log S=\tfrac12\log d+O(1)$. For the sparse exceptional set
apply \cite[Corollary 2.5]{Lamz} to the Euler--Kronecker
constant $\gamma_{\Q(\sqrt D)}=\gamma_{\rm Euler}+\lambda(D)$.
This gives $|\lambda(D)|\ll_\eta\log\log d$ off the indicated set.
Under the uniform zero-free hypothesis apply
\cite[Proposition 2.3]{Lamz} with $k=1$,
$\delta=\min(\varepsilon/2,1/4)$ and $y=(\log d)^{10/\delta}$.
For large $d$ the size condition on $k$ holds, and the resulting
Dirichlet polynomial is bounded by
$\sum_{n\le y}\Lambda_{\rm vM}(n)/n=O(\log y)$, with
$\Lambda_{\rm vM}$ the von Mangoldt function. We get
$|\lambda(D)|\ll_\varepsilon\log\log d$ on the entire sequence.
For the model construction let $H_D$ be the Hilbert class field and
$j=j(w)$, omitting the two exceptional $j$-values. Use the model
of \cite[(3.21)]{MM},
\[
 y^2=4x^3-27j(j-1728)x-27j(j-1728)^2.
\]
Replacing $(x,y)$ by $(4x,4y)$ as new coordinates gives an integral
monic short equation whose discriminant is a fixed nonzero constant
times $j^2(j-1728)^3$. We give the height and prime bounds since
the field now varies with $d$.

For a reduced CM representative $\tau$ put $y_\tau=\Im\tau$.
The function $R$ in \cite[(3.23)]{MM} satisfies
$R(\tau)=4\pi y_\tau-12\log y_\tau+O(1)$ by the eta product.
Its mean over classes is $(6+o(1))\log d$ by (5.4) there.
Since $y_\tau\ge\sqrt3/2$, the mean of $y_\tau$ is $O(\log d)$,
and Jensen bounds the mean of $\log y_\tau$ by $O(\log\log d)$.
The Fourier expansion gives
$\log(2+|j(\tau)|)\le2\pi y_\tau+O(1)$, hence its mean is at most
$(3+o(1))\log d$. By CM these are the embedding averages over $H_D$.
The minimal discriminant divides the displayed model discriminant.
Consequently the additive relative height $H$ of the cube satisfies
by \eqref{excess}
\[
 H\le \hs(E_w^3)+\tfrac{3}{12}(5\cdot3+o(1))\log d
 \le (9/2+o(1))\log d .
\]
It remains to choose a twist prime. For a rational prime $p$ put
\[
 T_p=\frac1{[H_D:\Q]}\sum_{\substack{v\mid p\\
                   \text{bad reduction}}}\log Nv .
\]
The same discriminant estimate gives $\sum_p T_p=O(\log d)$.
Exclude $2,3$, the primes ramified in $H_D$ (all divide $d$)
and the primes with $T_p>1/\log d$. This costs $O((\log d)^2)$
primes. Put $x=\exp((2/3)(\kappa\log S-H))$. We have
$x\ge d^{\kappa/3-3+o(1)}$, a positive power lower bound.
The prime number theorem in progressions on fixed relative
intervals supplies unexcluded primes $p\equiv1\bmod24$ with
$p/x\to1$.

Twist all three factors by the same $p$. At $2,3$ the twist is
locally trivial. At other places away from $p$, unit twists
preserve the minimal discriminant valuation by twisting a
minimal short equation and then twisting back. At a place
above $p$ the valuation increases by six at good reduction.
At a bad place the change is between $-6$ and $6$, by the same
two applications of twisting and minimality, since $v(p)=1$.
As $\sum_{v\mid p}\log Nv=[H_D:\Q]\log p$,
\eqref{excess} gives the new height
\[
 H+\tfrac32\log p+O(T_p)=\kappa\log S+o(1).
\]
This proves both laws.
\end{proof}
The uniform zero-free input is stated separately in view of the
reported scope in \cite{Qrh}. The numerical benchmark makes no
additional charge-duality assertion for odd discriminants.
\paragraph{Reproducible calculations.}
The three Python programs in \texttt{anc/} check the group action,
periods, pairing and sample conductor, charge and index calculations.
They do not verify the height comparison or count physical states.

\paragraph{Research and writing.}
Christopher D. Long directed this research. OpenAI Codex
developed arguments, searched the literature, wrote and ran the
verification programs, prepared most of the text and assisted with
independent reviews and revision. No part of this contribution has
been checked and understood by a human.

\end{document}